\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Boundary-domain zero modes and scalar phase quantization in a resonant SL(2,C) Baxter equation},pdfauthor={Atsuo Sadahiro},pdfsubject={Bridge-ZM v1.0.0; preprint}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}\newcommand{\HH}{\mathcal H}\newcommand{\Hb}{\overline{\mathcal H}}\newcommand{\Om}{\Omega}\newcommand{\dd}{\mathrm d}\newcommand{\diag}{\operatorname{diag}}\newcommand{\Rea}{\operatorname{Re}}\newcommand{\Ima}{\operatorname{Im}}\newcommand{\B}{\mathsf B}
\title{Boundary-domain zero modes and scalar phase quantization\\ in a resonant $SL(2,\C)$ Baxter equation}
\author{Atsuo Sadahiro\\ \small ORCID: \href{https://orcid.org/0009-0007-0245-0426}{0009-0007-0245-0426}}
\date{Version 1.0.0 \quad 10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We analyze the resonant three-site noncompact $SL(2,\C)$ Baxter differential equation at site and total spin one half in a flat cross-ratio Hilbert space. A scalar matching determinant factors as the difference of cubes of two connection coefficients. A real-interval boundary identity places the zeros of one coefficient in the open left half-plane. This supplies a model-specific Hermite--Biehler function whose de Branges phase enumerates all common holomorphic and antiholomorphic parameters. The corresponding joint states have compactly supported graph-norm approximants, placing them in the kernel of every nonnegative self-adjoint extension of the squared cubic generator on the prescribed test domain. Their span, including its permutation-fixed part, is infinite-dimensional. A positive comparison argument and complex logarithmic estimates give the leading cubic spectral law with a quantitative counting remainder, without presuming validity of semiclassical matching. The leading coefficient agrees with the previously known quasiclassical prediction. We distinguish the auxiliary common parameters from the zero eigenvalue of the squared generator and do not assert completeness of its kernel or identification with a physical volume operator.
\end{abstract}
\section{Introduction and scope}
The noncompact Heisenberg spin-chain formulation of high-energy QCD has a developed theory of Baxter equations, single-valued products, connection matrices and quasiclassical quantization \cite{DKKM,DKM}. The differential equation treated here is an exact specialization of that theory, not a new Baxter equation. At this specialization the three local exponents coalesce at each finite puncture. This suggests studying the boundary behavior directly, rather than importing generic nonresonant formulas or the spectrum of the usual reggeized-gluon representation. A separate motivation is a four-point Lorentzian group-averaging quotient with all exterior labels zero. Section~\ref{sec:haar} defines an auxiliary zero-label Haar model explicitly; application to another source realization is conditional on the specified norm and common-domain identification.

We isolate a mathematical problem on $L^2(\C,\dd^2t)$. The proposed contributions are a scalar factorization of the matching problem, a strict half-plane theorem from a semidefinite boundary identity, a compact-support graph-domain construction valid for all common modes, and rigorous leading and remainder estimates in the resonant model. The general phase mechanism belongs to Hermite--Biehler and de Branges theory \cite{dB,MNO}; the model-specific inputs are the strict half-plane property of the connection coefficient, the cubic factorization, and their connection to the graph-domain kernel construction. The leading coefficient and modular-three pattern have antecedents in quasiclassical spin-chain quantization \cite{DKM}; no priority claim is made for those predictions. Third-order dissipative boundary problems and complex Tauberian estimates also have substantial prior literature \cite{WAZ,U1,U2,UB,SA}. The comparison here does not establish priority over all singular third-order problems. A more comprehensive theorem-level literature comparison and independent expert review remain necessary; this work makes no claim of established priority.

\section{Model and main results}
Let $\Om=\C\setminus\{0,1\}$, $p=t(t-1)$ and $q=-p$. Use Wirtinger derivatives (so $\partial_t t=1$, $\partial_t\bar t=0$), and set
\begin{equation}\label{eq:H}
 \HH=p^2\partial_t^3+3pp'\partial_t^2+(7p+1)\partial_t+\tfrac12p',\qquad
 S_0=-2(\HH-\Hb)\quad\text{on }D=C_c^\infty(\Om).
\end{equation}
Here $\Hb$ is the same real-coefficient expression in $\bar t$, not notation for a closed adjoint. On $D$ the formal bilinear transpose is $\HH^T=-\HH$ and $S_0$ is symmetric. In particular $S_0^2$ is nonnegative; its Friedrichs extension exists. Throughout, $A$ denotes \emph{any} nonnegative self-adjoint extension of $S_0^2$ on $D$. A larger prescribed invariant smooth core is allowed provided its action agrees on $D$. Inner products are conjugate-linear in the first slot. We study global single-valued distributional solutions on $\Om$ of
\begin{equation}\label{eq:joint}
 \HH f=\lambda f,\qquad \Hb f=\lambda f .
\end{equation}
Their $L^2$ membership is a conclusion of Lemma~\ref{lem:graph}, not an initial restriction. Define $\B=\mathrm B(1/3,1/3)$, where $\mathrm B$ is Euler's beta function.
\begin{theorem}[Common parameters and boundary-domain kernel]\label{th:main}
The parameters in \eqref{eq:joint} admitting nonzero solutions are exactly $0$ and $\pm i\nu_n$, with $0<\nu_1<\nu_2<\cdots\to\infty$. Each joint solution space has complex dimension one. The matching zeros are simple, and the corresponding lines are pairwise orthogonal in $L^2$. Every line lies in $\ker A$ for every extension specified above. In particular $\dim\ker A=\infty$.

The unitary involutions $Rf(t)=f(1-t)$ and $If(t)=|t|^{-2}f(1/t)$ generate the permutation action through $S_4/V_4\cong S_3$. In the span of the joint lines at $|\lambda|\le r$, the fixed and sign dimensions are $1+\lfloor N(r)/3\rfloor$ and $\lfloor N(r)/3\rfloor$, respectively, and there are $N(r)-\lfloor N(r)/3\rfloor$ standard doublets, where $N(r)=\#\{n:\nu_n\le r\}$. In particular the fixed part of $\ker A$ is infinite-dimensional.
\end{theorem}
\begin{theorem}[Counting and weighted counting]\label{th:weyl}
As $r\to\infty$,
\begin{align}
 N(r)&=\frac{3\B}{2\pi}r^{1/3}+O\!\left(r^{1/3}\sqrt{\frac{\log\log r}{\log r}}\right),\label{eq:count}\\
 \frac{\nu_n}{n^3}&\longrightarrow \left(\frac{\Gamma(2/3)^3}{2\pi}\right)^3,\label{eq:limit}\\
 \sum_{n\ge1}\frac{r^2}{r^2+\nu_n^2}&=\frac{\B}{2}r^{1/3}+O(r^{1/6}\sqrt{\log r}).\label{eq:smooth}
\end{align}
The count concerns the auxiliary parameters of \eqref{eq:joint}, not distinct energies of $A$. Neither completeness of the constructed lines nor a gap above zero is asserted. The remainder in \eqref{eq:count} is not claimed sharp or equipped with a practical finite-$r$ threshold.
\end{theorem}

\section{Resonant local solutions and the graph domain}\label{sec:local}
Put $E=t\partial_t$. Direct expansion yields
\begin{equation}\label{eq:euler}
 t(\HH-\lambda)=E^3-t(2E^3+3E^2+2E+1/2+\lambda)+t^2(E+1)^3.
\end{equation}
For $|s|<1/4$, set $a_{-1}=0$, $a_0=1$ and
\begin{align}
 (n+s)^3a_n={}&[2(n-1+s)^3+3(n-1+s)^2+2(n-1+s)\notag\\
 &\qquad+1/2+\lambda]a_{n-1}-(n-1+s)^3a_{n-2}.\label{eq:rec}
\end{align}
The series $Y_s=(2t)^s\sum_{n\ge0}a_n t^n$ converges normally near zero on compact parameter sets by geometric majorization. Substitution in \eqref{eq:euler} gives $t(\HH-\lambda)Y_s=s^3(2t)^s$. Consequently the three functions $y_j=[s^j]Y_s$, $j=0,1,2$, form a basis, with leading terms $1,\log(2t),\log^2(2t)/2$. Their distinct logarithmic degrees prove independence. The same basis reaches $1/2$ (see Lemma~\ref{lem:growth}). Reflection and inversion obey
\begin{equation}\label{eq:cov}
 \HH_t[y(1-t)]=-(\HH y)(1-t),\qquad
 \HH_t[t^{-1}y(1/t)]=-t^{-1}(\HH y)(1/t).
\end{equation}
These identities follow from the chain rule and hold for arbitrary smooth holomorphic tests; they extend to the two-variable expressions using the other coordinate as a parameter. Thus the local bases at $1$ and $\infty$ use parameter $-\lambda$, with the factor $t^{-1}$ at infinity. In the column $y=(y_0,y_1,y_2)^T$, positive monodromy at zero is $\exp(2\pi i N_0)$ with $(N_0)_{10}=(N_0)_{21}=1$ and other entries zero.

\begin{lemma}[Local product form]\label{lem:local}
Every distributional solution of \eqref{eq:joint} is real analytic on ordinary-point neighborhoods. In a simply connected local chart it is $y(t)^T C y(\bar t)$ with constant matrix $C$. The second basis uses the \emph{same} $\lambda$, not its conjugate. Around a puncture at which the normalized Frobenius basis is used, single-valuedness is equivalent to
\begin{equation}\label{eq:hankel}
 C=\begin{pmatrix}b_0&b_1&b_2\\ b_1&b_2&0\\ b_2&0&0\end{pmatrix}.
\end{equation}
In particular the total logarithmic degree is at most two.
\end{lemma}
\begin{proof}
Multiplying the jet vector $(f,\partial_t f,\partial_t^2 f)^T$ by the inverse holomorphic fundamental jet matrix reduces the first equation to a distributional Cauchy--Riemann equation for the three coefficients. They are antiholomorphic by the distributional Cauchy--Riemann lemma: applying $\partial_{\bar t}$ to the distributional equation gives the harmonic equation, whose distributional solutions are smooth by elliptic regularity \cite{Hormander}. The second equation then gives the antiholomorphic ordinary differential equation for each coefficient. The nine product solutions are independent by invertibility of both jet matrices. The physical turn makes opposite turns in the two coordinates. Thus $\exp(cN_0)^T C\exp(-cN_0)=C$, with $c=2\pi i$, and this holds for all integral multiples of $c$. Comparing the coefficient of the turn number gives $N_0^TC=CN_0$, which is also sufficient. Solving this linear system gives \eqref{eq:hankel}. Equivalently the products are the first three coefficients of $Y_s(t)Y_s(\bar t)$, with powers of $\log(2t)+\log(2\bar t)$. Hence near a finite puncture $f=\sum_{j=0}^2 c_j(t,\bar t)\log^j|t|$, with analytic coefficients in the corresponding local coordinates. The infinity statement includes the unitary density factor from \eqref{eq:cov}.
\end{proof}

\begin{lemma}[Joint graph approximation]\label{lem:graph}
Every global solution of \eqref{eq:joint} is in $L^2$ and admits $f_T\in D$ such that $f_T\to f$, $\HH f_T\to\lambda f$ and $\Hb f_T\to\lambda f$ in $L^2$. In fact the squared commutator error on each puncture shell is $O(T^{-1})$.
\end{lemma}
\begin{proof}
The finite-puncture bound $O(1+|\log r|^2)$ is square-integrable against $r\dd r\dd\phi$. At infinity use the unitary transformation $I$ of \eqref{eq:cov}. At zero write $u=-\log|t|$. Choose a smooth cutoff $\chi(u/T)$ equal to one for $u/T\le1$ and zero for $u/T\ge2$, and use the corresponding cutoffs in $1-t$ and $1/t$. The shells are disjoint for large $T$. Their product times $f$ is in $D$ and converges in norm by dominated convergence.

On a shell $T\le u\le2T$, $E^j\chi=O(T^{-j})$ for $j\ge1$, since $Eu=-1/2$. Positive Euler derivatives of the analytic coefficients of the log polynomial are $O(r)$. For $k=0,1,2$, $E^k f=O(T^{2-k}+rT^2)$. In the commutator of \eqref{eq:euler} with $\chi$, each leading $E^3$ Leibniz term is $O(T^{-1})$ before division by $t$; the other derivative coefficients vanish at least linearly at zero. Thus $|[\HH,\chi]f|\le C/(rT)$. Squared integration is $O(T^{-2}\int_{e^{-2T}}^{e^{-T}}\dd r/r)=O(T^{-1})$. The barred expression and the other charts give the same estimate by \eqref{eq:cov}. Since the scalar term commutes with the cutoffs, the claimed graph limits follow.
\end{proof}
\paragraph{Extension-independent kernel consequence.} For each specified extension $A$, $f_T\in\operatorname{Dom} A$ and $Af_T=S_0^2 f_T$. Thus $\|A^{1/2}f_T\|^2=\langle f_T,Af_T\rangle=\|S_0f_T\|^2\to0$. Closedness gives $A^{1/2}f=0$ and spectral calculus gives $f\in\operatorname{Dom} A$, $Af=0$. No convergence of $S_0^2f_T$ is needed. The formal transpose identity follows either by expanding coefficients or from $\HH=\partial_t q\partial_t q\partial_t-q\partial_t-q'/2$. Passing the integration-by-parts pairing to graph limits yields
\begin{equation}\label{eq:orth}
 (\mu+\bar\lambda)\langle f_\lambda,f_\mu\rangle=0.
\end{equation}
Hence every common parameter with a nonzero solution is purely imaginary, and lines with distinct parameters are orthogonal.

\section{Global matching and a scalar connection coefficient}\label{sec:match}
\begin{lemma}[Irreducibility and dimension]\label{lem:irr}
For every $\lambda\in\C$, the holomorphic solution system of $\HH y=\lambda y$ has irreducible monodromy. A nonzero global common solution of \eqref{eq:joint} is unique up to a scalar, and its local coefficient matrices in \eqref{eq:hankel} are invertible.
\end{lemma}
\begin{proof}
An invariant line must be fixed by both finite-puncture monodromies, which are unipotent. Its solution would extend holomorphically across both finite punctures, and be $t^{-1}$ times an analytic function of $1/t$ at infinity. The monodromy at infinity is the inverse of the product of the finite-puncture monodromies (with compatible based loops). Hence the line solution is single-valued there as well, and only the log-free part of the Frobenius basis can occur. Liouville's theorem then contradicts nonzero initial data. For invariant planes use the dual equation at $-\lambda$. If $\HH=\sum_{k=0}^3 h_k\partial_t^k$, the bilinear concomitant
\[
 z h_3 y''-(z h_3)'y'+(z h_3)''y+z h_2 y'-(z h_2)'y+z h_1 y
\]
has derivative $z\HH y+y\HH z$ and is constant between solutions at $\lambda$ and $-\lambda$. Its jet pairing is nondegenerate (determinant $p^6$). The annihilator of an invariant plane would be an invariant line for the dual system, already excluded.

At a real basepoint, positive based loops along real stems in the holomorphic variable correspond to their inverses in the antiholomorphic variable. If $M_j$ act on the fundamental column, the global condition is $M_j^TC=CM_j$. A nonzero intertwiner is invertible by irreducibility, and two such intertwiners differ by a scalar by Schur's lemma. This proves the assertion, also for the bases obtained by changing charts.
\end{proof}

Let $J(\lambda)_{kj}=y_j^{(k)}(1/2)$, $k,j=0,1,2$, $D_1=\diag(1,-1,1)$, and
\[
 T(\lambda)=J(\lambda)^{-1}D_1J(-\lambda),\quad
 g(\lambda)=T(\lambda)_{20},\quad h(\lambda)=(T(\lambda)^{-1})_{20},
\]
where indices start at zero. Abel's identity and the leading Frobenius logs give Wronskian $q^{-3}$ on $(0,1)$, hence $\det J=64$, $\det T=-1$, $T(-\lambda)=T(\lambda)^{-1}$ and $h(\lambda)=g(-\lambda)$. In particular $h$ is the coefficient of $\log^2(2(1-t))/2$ at the right endpoint of the left regular solution normalized by $y(0)=1$.

Write $C_0=e_{00}$, $C_1=e_{01}+e_{10}$ and $C_2=e_{02}+e_{11}+e_{20}$ for the three templates in \eqref{eq:hankel}. Let $V(X)$ have columns given by the six upper entries of $XC_jX^T$, in the order $(00,01,02,11,12,22)$. At the midpoint the two single-valued subspaces have jet columns $V(J(\lambda))$ and $V(D_1 J(-\lambda))$. The matching determinant is
\begin{equation}\label{eq:det}
 \Delta(\lambda)=\det[\,V(J(\lambda))\mid V(D_1J(-\lambda))\,].
\end{equation}
Each block is injective. Equality of mixed jets gives equality of the local product solutions, and the two finite loops generate the fundamental group. Thus $\Delta(\lambda)=0$ is equivalent to global single-valued solvability of \eqref{eq:joint}.

\begin{proposition}[Cubic factorization]\label{prop:factor}
$\Delta(\lambda)=64^4(g(\lambda)^3-h(\lambda)^3)$.
\end{proposition}
\begin{proof}
Congruence by $J$ on symmetric $3\times3$ matrices has determinant $(\det J)^4$ (diagonal matrices and polynomial continuation through diagonalizable matrices suffice). For a general matrix $X$ with rows $(a,b,c),(d,e,f),(g_0,h_0,i)$, expanding the determinant using the first three columns gives
\[
 \det[\,V(1)\mid V(X)\,]=(d h_0-e g_0)^3-\det(X)g_0^3.
\]
Here $V(1)$ means $V(I_3)$. This is a polynomial identity, obtainable by subtracting the first-column templates from the last block and taking the resulting $3\times3$ determinant. Apply it to $T$. The minor equals $\det(T)(T^{-1})_{20}$ and $\det T=-1$, proving the formula. In particular $\Delta$ is odd with real Taylor coefficients.
\end{proof}

\begin{lemma}[Entire growth]\label{lem:growth}
The entries of $J$, the functions $g,h$ and the determinant $\Delta$ are entire with logarithmic maximum modulus $O(r^{1/3})$ as $r\to\infty$ (for functions not identically zero).
\end{lemma}
\begin{proof}
Set $d_n=a_n-a_{n-1}$, $d_0=1$. The recurrence \eqref{eq:rec} gives
\[
 d_n=B_nd_{n-1}+e_na_{n-1},\qquad B_n=\frac{(n-1+s)^3}{(n+s)^3},\quad e_n=\frac{\lambda-n-s+1/2}{(n+s)^3}.
\]
On $|s|\le1/4$, $|\lambda|\le r$, $r\ge1$, $|B_n|\le1$ and $|e_n|\le(64/27)(n^{-2}+(r+1)n^{-3})$. Let $K=32+8\lceil(r+1)^{1/3}\rceil$. For $n\le K$, $\max(|a_n|,|d_n|)\le7(K/n)^3\max(|a_{n-1}|,|d_{n-1}|)$. Each factor $7(K/n)^3$ is at least one for $n\le K$, so every prefix product is bounded by $7^K K^{3K}/(K!)^3\le(7e^3)^K$. For $n>K$, $|e_n|<1/100$. With $M_{n-1}=\max(|a_{n-1}|,8|d_{n-1}|)$ we have $8|d_n|\le(1+8/100)M_{n-1}$ and $|a_n|\le(1+1/8+1/100)M_{n-1}$, since $a_n=a_{n-1}+d_n$. Thus $M_n\le(23/20)M_{n-1}$. Thus $|a_n|\le M(23/20)^n$ for $M=8(7e^3)^K$. This bound proves convergence past $1/2$. At $1/2$ the formula for $J_{kj}$ is
\[
 \sum_{n\ge0}2^{k-n}[s^j](n+s)_{\underline k}a_n,
\]
where the underline denotes the falling factorial. Cauchy's coefficient estimate on $|s|=1/4$ bounds this by $64M\sum_{n\ge0}(n+2)^2(23/40)^n$. Normal convergence proves entire dependence and the claimed bound for $J$. Cramer's rule, $\det J=64$, and \eqref{eq:det} give the same logarithmic order for the remaining functions.
\end{proof}

\section{Half-plane location and positive-real growth}\label{sec:halfplane}
\begin{theorem}[Strict half-plane theorem]\label{th:half}
Every zero of $h$ is in $\Rea\lambda<0$.
\end{theorem}
\begin{proof}
On the real interval put $x=\log(t/(1-t))$ and $q=t(1-t)$. The left regular solution satisfies
\begin{equation}\label{eq:realode}
 y_{xxx}-qy_x-\tfrac12q_x y=\lambda qy.
\end{equation}
The boundary expression $\mathcal E=2\Rea(\bar y y_{xx})-|y_x|^2-q|y|^2$ has derivative $2\Rea\lambda\,q|y|^2$. If $h(\lambda)=0$, the left expansion is $y=1+O(e^x)$ and the right expansion is $y=a+b x+O(e^{-x}(1+x^2))$, with the corresponding differentiated remainders. Integrating the boundary identity gives
\[
 2\Rea\lambda\int_0^1 |y(t)|^2\dd t=-|b|^2.
\]
If $b=0$, the solution is log-free at both finite punctures. Its monodromy at infinity would also be trivial, as the inverse of the finite-loop product. By \eqref{eq:cov} and the Frobenius basis it would be entire and tend to zero at infinity, contradicting $y(0)=1$. Thus $b\ne0$. The integral is finite and positive, giving the strict result. The proof makes no assertion that the zeros of $h$ themselves are real or simple.
\end{proof}

\begin{lemma}[Growth with a logarithmic error]\label{lem:realgrowth}
For real $r\ge1$, $h(r)>0$ and
\begin{equation}\label{eq:hbound}
 \B r^{1/3}-6\log r-12\le\log h(r)\le\B r^{1/3}+6\log r+15.
\end{equation}
\end{lemma}
\begin{proof}
Write $d=q_x/q=1-2t$, $k=r^{1/3}$, $a=kq^{1/3}$ and $L=\log r$. In this proof primes denote $x$ derivatives. The regular expansion $y=1+(r+1/2)t+O(t^2)$ and the cooperative system $y'''=qy'+q(r+d/2)y$ show $y\ge1$, $y',y'',y'''>0$ on the entire real axis. The expansion at the right gives $h(r)=\lim_{x\to\infty}y''(x)>0$.

On $[-L,L]$ put $w=(y,y'/a,y''/a^2)^T$. Its system is
\[
 w_0'=a w_1,\qquad w_1'=a w_2-\tfrac d3 w_1,\qquad
 w_2'=a(1+d/(2r))w_0+(q/a)w_1-\tfrac{2d}3w_2.
\]
The row sums lie in $[a-3,a+3]$, since $|d|\le1$, $a\le r$, and $q/a\le1$. The off-diagonal entries are nonnegative, so comparison with vectors having all components equal gives
\begin{equation}\label{eq:central}
 \min_j w_j(-L)e^{\int_{-L}^L a\dd x-6L}\le w_i(L)
 \le\max_j w_j(-L)e^{\int_{-L}^L a\dd x+6L}.
\end{equation}
For the left tail put $s=-L-x\ge0$. The equation yields $y'''\le(3/2)e^{-s}(y+y')$. Integrating from $-\infty$ and using monotonicity of $V=y+y'+y''$ gives the Volterra majorant
\[
 V(x)\le1+\int_{-\infty}^x(1+x-u+(x-u)^2/2)(3/2)e^{u+L}V(u)\dd u.
\]
For $u\le x\le-L$ the kernel is bounded by the integrable function $K_L(u)=(3/2)e^{u+L}[1+(-L-u)+(-L-u)^2/2]$, independent of $x$. Its integral over $(-\infty,-L]$ is $9/2$. Integral Gronwall gives $V(-L)\le e^{9/2}$. On $[-L-1,-L-1/2]$ we have $q\ge e^{-1}/(4r)$ and $r+d/2\ge r/2$; integrating $y'''\ge1/(8e)$ gives $y''(-L)\ge1/(16e)$, $y'(-L)\ge1/(32e)$. At both endpoints $4^{-1/3}\le a\le1$. Hence $\min_j w_j(-L)\ge1/96$ and $\max_j w_j(-L)\le3e^{9/2}$.

On the right tail $s=x-L\ge0$, the same upper bound $y'''\le(3/2)e^{-s}(y+y')$ holds. Monotonicity of $y''$ and integration give $y(L+s)+y'(L+s)\le(1+s)^2[y(L)+y'(L)+y''(L+s)]$. Gronwall applied to the latter bracket has coefficient integral $\frac32\int_0^\infty e^{-s}(1+s)^2\dd s=15/2$. Consequently
\[
 \tfrac13\min_j w_j(L)\le h(r)\le3e^{15/2}\max_j w_j(L).
\]
Finally $q\le e^{-|x|}$ bounds the lost action outside $[-L,L]$ by $6$; the full action is $k\int_{\R}q^{1/3}\dd x=k\int_0^1[t(1-t)]^{-2/3}\dd t=k\B$. Combining the preceding constants with \eqref{eq:central} proves \eqref{eq:hbound} (using $\log288<6$ and $\log9<3$).
\end{proof}

\section{Exact phase quantization and permutation sectors}\label{sec:phase}
By Lemma~\ref{lem:growth} and \eqref{eq:hbound}, $h$ is a nonpolynomial entire function of order at most $1/3$. Hadamard factorization for order less than one \cite{Levin} gives
\[
 h(z)=h(0)\prod_j(1-z/\zeta_j),\qquad \Rea\zeta_j<0,\quad \sum_j|\zeta_j|^{-1}<\infty.
\]
There are infinitely many zeros, counted with multiplicity. Since $h$ has real coefficients, the nonreal zeros occur in conjugate pairs. For $\Rea z>0$, conjugate reindexing of the absolutely convergent product shows
\[
 \left|\frac{h(-z)}{h(z)}\right|=\prod_j\frac{|z+\bar\zeta_j|}{|z-\zeta_j|}<1,
\]
because the squared denominator minus squared numerator is $-4\Rea z\,\Rea\zeta_j>0$. Strictness follows by retaining a single factor; if a numerator vanishes the inequality is immediate. This is a concrete instance of the classical Hermite--Biehler mechanism \cite{dB,MNO}. Put $\mathcal E_B(z)=h(-iz)$ and $\mathcal E_B^*(z)=\overline{\mathcal E_B(\bar z)}=h(iz)$. The strict ratio above implies $|\mathcal E_B^*(z)|<|\mathcal E_B(z)|$ for $\Ima z>0$; $\mathcal E_B$ has no real zeros, and $\mathcal E_B^3$ is again Hermite--Biehler. The matching determinant satisfies
\[
 \Delta(ix)=64^4(\mathcal E_B(x)^3-\mathcal E_B^*(x)^3).
\]
The phase, normalized at the origin, is the classical de Branges phase. The following argument exhibits its normalization and unbounded range for this coefficient, not a new general phase theorem.

On the imaginary axis $h$ is nonzero and $g(i\nu)=\overline{h(i\nu)}$. Define $\theta(\nu)=\arg(h(i\nu)/h(0))$ by continuous unwrapping with $\theta(0)=0$. Logarithmic differentiation gives
\begin{equation}\label{eq:phase}
 \theta'(\nu)=\Rea\frac{h'(i\nu)}{h(i\nu)}=\sum_j\frac{-\Rea\zeta_j}{(\Rea\zeta_j)^2+(\nu-\Ima\zeta_j)^2}>0.
\end{equation}
Each negative real zero contributes $\pi/2$ to the integral of its term over $[0,\infty)$ and each conjugate pair contributes $\pi$. Tonelli implies $\theta(\nu)\to\infty$ there. The factorization in Proposition~\ref{prop:factor} now gives all roots exactly:
\begin{equation}\label{eq:enumerate}
 \theta(\nu_n)=\frac{n\pi}3,\qquad N(r)=\left\lfloor\frac{3\theta(r)}\pi\right\rfloor.
\end{equation}
No root lies off the imaginary axis by the strict half-plane ratio and reflection. All roots are simple by \eqref{eq:phase} and differentiation of $g^3/h^3-1=e^{-6i\theta}-1$ on that axis, including the origin. This proves the first part of Theorem~\ref{th:main}, using Lemmas~\ref{lem:graph} and \ref{lem:irr} and \eqref{eq:orth}. Notice that there is no reliance on numerical root isolation or on the construction of generalized eigenvectors.

\subsection{Symmetry of the zero-parameter state}
An explicit zero-parameter state helps identify its permutation character. Define
\[
 B(t)=\int_{\C}\frac{\dd^2z}{|z(z-1)(z-t)|},\qquad f_0(t)=B(t)^2.
\]
This converges for distinct branch points. The elliptic curve $Y^2=z(z-1)(z-t)$ carries the differential $\omega=\dd z/Y$. Its area $\frac i2\int\omega\wedge\bar\omega$ is $2B(t)$ by the two sheets. For a positively oriented symplectic homology basis with periods $a,b$, the bilinear identity is $\int\omega\wedge\bar\omega=a\bar b-b\bar a$, so $2B(t)=\Ima(\bar a b)$. This follows by cutting along the basis, integrating a primitive of $\omega$ against $\bar\omega$ along the polygon boundary by Stokes, and pairing opposite edges. Periods satisfy $p u''+p'u'+u/4=0$: applying this differential expression under the period integral gives the exact $z$-differential of $-z(z-1)/(2(z-t)Y)$. The symmetric square of this second-order equation is precisely $\HH$; for normalized coefficients $P=p'/p,Q=1/(4p)$ the symmetric-square coefficients are $3P$, $P'+4Q+2P^2$, $2Q'+4PQ$. Thus $\HH f_0=\Hb f_0=0$. The integral changes by $B(1-t)=B(t)$ and $B(1/t)=|t|B(t)$, by variable substitution. Therefore $f_0$ is invariant under $R,I$ and is nonzero. Lemma~\ref{lem:graph} applies without having to separately specify its boundary domain.

\subsection{Character and invariant combinations}
The unitary maps $R,I$ reverse $\lambda$ by \eqref{eq:cov}. They generate the six-element cross-ratio group, with $U=IR$ satisfying $U^3=1$ and preserving $\lambda$. For a common state let $C_L,C_R$ be its matrices \eqref{eq:hankel} at zero and one, with last anti-diagonal entries $c_L,c_R$. They are nonzero by Lemma~\ref{lem:irr} and $\det C=-b_2^3$. Matching gives $C_L=T C_R T^T$. Multiplying by $T^{-T}$ and reading the $(2,2)$ entry gives $c_Lh=gc_R$. The leading log-square coefficient of $Uf(t)=|t|^{-2}f(1-1/t)$ at $1$ is $2c_L$, while that of $f$ is $2c_R$. Uniqueness of the common line implies
\[
 Uf=\frac gh f,\qquad \frac{g(i\nu_n)}{h(i\nu_n)}=e^{-2\pi i n/3}.
\]
Normalize $f_n$ and take $f_{-n}=Rf_n$. Each pair is orthonormal. If $3\mid n$, the normalized sum is fixed by $R,U$ and their generated group, and the normalized difference is in the sign representation. If $3\nmid n$, the pair is the standard two-dimensional representation, with no fixed vector. Together with $f_0$ this gives the exact counts stated in Theorem~\ref{th:main}, for the constructed span. The extension $A$ itself need not have permutation-invariant boundary conditions for these vectors to belong to its kernel. No exhaustiveness of the full $S_0$ or $A$ kernel is implied.

\section{Counting from the analytic logarithm}\label{sec:count}
\subsection{Real-axis estimate and product}
Let $r\ge1$ be real. For one fixed zero $\zeta$ of $h$ with $a_0=-\Rea\zeta>0$, keeping its factor in the absolute ratio yields
\[
 1-|h(-r)/h(r)|\ge \frac{2ra_0}{(r+|\zeta|)^2}\ge\frac{a_0}{2r}\quad(r\ge|\zeta|).
\]
Thus the cubic factorization and \eqref{eq:hbound} give $\log|\Delta(r)|=3\B r^{1/3}+O(\log r)$. Hadamard factorization, the oddness and the simple imaginary zeros give
\begin{equation}\label{eq:product}
 \Delta(z)=\Delta'(0)z\prod_{n\ge1}(1+z^2/\nu_n^2).
\end{equation}
For real $r>0$, define $L(r)=\sum_n\log(1+r^2/\nu_n^2)$. Put $\alpha=1/3$ and $K=3\B$. Then
\begin{equation}\label{eq:realL}
 L(r)=Kr^\alpha+O(\log r),\qquad
 L(r)=\int_0^\infty\frac{2r^2N(t)}{t(t^2+r^2)}\dd t.
\end{equation}
The integral follows by summing the integral of each term (Tonelli). Since $L(r)\ge N(r)\log2$ and the roots are discrete and isolated from zero on the positive ray, $N(t)\le C_0 t^\alpha$ for all $t>0$.

\subsection{Quantitative unsmoothing}
Define on $\Rea z>0$ the analytic function
\[
 L(z)=\sum_n[\operatorname{Log}(z-i\nu_n)+\operatorname{Log}(z+i\nu_n)-2\log\nu_n],
\]
where each logarithm has argument in $(-\pi/2,\pi/2)$. The terms grouped in brackets converge normally on compact sets, by $\sum_n\nu_n^{-2}<\infty$. The integral in \eqref{eq:realL} extends to this half-plane by analytic continuation. For $z=re^{i\phi}$, $|t^2+z^2|\ge\cos\phi(t^2+r^2)$, so
\begin{equation}\label{eq:sector}
 |L(z)|\le C_1 r^\alpha/\cos\phi.
\end{equation}
Here the fixed integral $\int_0^\infty2u^{\alpha-1}/(1+u^2)\dd u$ equals $\pi\csc(\pi\alpha/2)$. Write $w=x+iy$ and $F(w)=e^{-\alpha w}L(e^w)-K$. On the real axis $|F(x)|\le C_2(1+x)e^{-\alpha x}$ for large $x$. On $|y|\le\pi/2-\delta/2$ we have $|F(w)|\le C_3/\delta$ for $0<\delta\le1/4$ by \eqref{eq:sector}.

Fix a large $X$ and the rectangle $[X/2,3X/2]\times[0,b]$, $b=\pi/2-\delta/2$. Let $m=C_2(1+3X/2)e^{-\alpha X/2}$ be its bottom bound and $M=C_3/\delta\ge1$ the remaining boundary bound. For large $X$, $\log(M/m)\ge\alpha X/3$. The harmonic barrier
\[
 H_*(x,y)=\frac{b-y}{b}-\frac{\cosh(x-X)\cos(y-b/2)}{\cosh(X/2)\cos(b/2)}
\]
is at most one on the bottom and nonpositive on the other three sides. For $x=X$, $0\le y\le\pi/2-\delta$, it is at least $\delta/\pi-4e^{-X/2}$, hence at least $\delta/(2\pi)$ if $\delta\ge8\pi e^{-X/2}$. Subharmonic comparison of $\log|F|$ with $\log M-H_*\log(M/m)$ gives
\begin{equation}\label{eq:propagation}
 |F(X+iy)|\le C_3\delta^{-1}e^{-\alpha\delta X/(6\pi)}.
\end{equation}
This propagation does not claim uniformity at the zeros on the imaginary axis.

For large $r$ put $X_0=\log r$, $\delta=1024\log X_0/X_0$, $\varepsilon=\sqrt\delta$, and
\[
 x=4\delta r,\quad y_\pm=(1\pm\varepsilon)r,\quad z_\pm=x+i y_\pm.
\]
Eventually $\delta\le1/16$. The arguments of $z_\pm$ have distance at least $\delta$ from $\pi/2$. Apply \eqref{eq:propagation} separately with $X=X_\pm=\log|z_\pm|$, keeping $X_0=\log r$ in the definition of $\delta$. Since $X_\pm=X_0+O(\varepsilon)\ge X_0/2$, the required inequality $\delta\ge8\pi e^{-X_\pm/2}$ holds eventually and the exponential bound including its prefactor is $O(X_0^{-2})$. Thus \eqref{eq:propagation} yields $L(z_\pm)=Kz_\pm^\alpha+O(r^\alpha X_0^{-2})$. By differentiating the principal power on the segment from $ir$, with distance from zero at least $3r/4$ and length at most $2\varepsilon r$,
\begin{equation}\label{eq:imL}
 \Ima L(z_\pm)=K\sin(\pi\alpha/2)r^\alpha+O(\varepsilon r^\alpha).
\end{equation}
Each term in this analytic logarithm has nonnegative imaginary part
\[
 p_n(x,y)=\arctan((y-\nu_n)/x)+\arctan((y+\nu_n)/x)\in[0,\pi),\quad y\ge0.
\]
If $\nu_n\le r$, then $p_n(x,y_+)\ge\pi-2x/(\varepsilon r)=\pi-8\varepsilon$. Hence $(\pi-8\varepsilon)N(r)\le\Ima L(z_+)$. For $\nu_n>r$, integration of the derivative of arctangent gives
\[
 p_n(x,y_-)\le \frac{2xy_-}{\nu_n^2-y_-^2}\le\frac{8\delta r^2}{\varepsilon\nu_n^2}.
\]
The tail sum $\sum_{\nu_n>r}\nu_n^{-2}$ is at most $2C_0r^{\alpha-2}/(2-\alpha)$ by integration of the counting function. Therefore $\Ima L(z_-)\le\pi N(r)+O(\varepsilon r^\alpha)$. These two bounds and \eqref{eq:imL} prove \eqref{eq:count}, since $K\sin(\pi\alpha/2)/\pi=3\B/(2\pi)$. Inversion at $r=\nu_n$ gives \eqref{eq:limit}; the equality of constants uses the beta-gamma and reflection identities. The count includes a root at the endpoint. The resulting bound is deliberately weak and does not provide individual consecutive-gap asymptotics.

\subsection{Weighted count}
Put $U=r^2$ and $J_*(U)=L(\sqrt U)$. By \eqref{eq:product}, $J_*$ is increasing and concave with derivative $\sum_n(U+\nu_n^2)^{-1}$. Equation \eqref{eq:realL} gives $J_*(U)=KU^\beta+O(\log U)$, $\beta=1/6$. Forward and backward secants at $U(1\pm s)$ bracket $J_*'(U)$ for $0<s<1/2$. Taylor expansion of the leading term gives
\[
 UJ_*'(U)=K\beta U^\beta+O(U^\beta s+\log U/s).
\]
Choosing $s=\sqrt{\log U/U^\beta}$ proves \eqref{eq:smooth}. This concludes Theorem~\ref{th:weyl}. The stronger remainder for the smoothed sum does not imply a stronger unsmoothed error bound.

\section{An explicit auxiliary Haar model and conditional application}\label{sec:haar}
The previous theorems concern the abstract differential problem. To make the application reproducible we specify a four-point zero-label auxiliary model by the following data, rather than requiring an unpublished source convention. No identification with a finite-width physical packet or with a physical volume operator is assumed.

\paragraph{(H1) Representation and averaging.} Let $\mathcal M$ be the ordered distinct-point locus in $(S^2)^4$. Use four identical zero-label spherical legs (in this model $\rho_i=0$ means the following precise action). In the stereographic coordinate $n=(2\Rea z,2\Ima z,1-|z|^2)/(1+|z|^2)$ the measure is $\dd\Omega/(4\pi)=\dd^2z/[\pi(1+|z|^2)^2]$. Passing to the flat representative divides each leg by $1+|z_i|^2$. For $g^{-1}=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ with determinant one, each flat leg transforms by
\[
 (U_g F)(z)=|cz+d|^{-2}F((az+b)/(cz+d)).
\]
The action factors through $G=PSL(2,\C)=SL(2,\C)/\{\pm I\}$; we average once with Haar measure of $G$. The group is unimodular. The source test space $\Phi_c$ is the space of smooth four-leg functions compactly supported in $\mathcal M$, extended by zero on its complement. All averaging and integration-by-parts statements below refer to this space, not a maximal source domain.

\paragraph{(H2) Positive quotient and common test space.} Write $z_{ij}=z_i-z_j$ and
\[
 t=\frac{z_{41}z_{23}}{z_{43}z_{21}},\qquad P=(z_{12}z_{34})^{-1},\quad W=|P|^2.
\]
A triple of distinct points is a freely transitive orbit of $G$, not of the double cover $SL(2,\C)$. Fix the reference triple $(0,1,\infty)$; each ordered triple determines a unique $g\in G$. The fourth point is then specified by $t\in\Om$, giving coordinates $(g,t)$ on $\mathcal M$. The invariant flat lift of a shape test $f$ is $Wf(t)$. Indeed the conformal covariance of $W$ cancels the four weight factors, and direct differentiation gives
\[
 W^2|\partial z_4/\partial t|^2=|z_{12}z_{23}z_{13}|^{-2}.
\]
The triple density on the right times the three flat measures is invariant under $G$, so is Haar measure up to a fixed constant. Coordinate changes across stereographic poles use the prescribed density weights; the displayed finite chart has full measure. Write $\phi_{\rm flat}=WF(g,t)$ and $\psi_{\rm flat}=WG_1(g,t)$. The one-average rigging form, by Haar invariance and Fubini on compact source supports, is
\[
 \eta(\phi,\psi)=c_*\int_{\Om}\overline{\mathcal R\phi(t)}\,\mathcal R\psi(t)\dd^2t,
 \qquad \mathcal R\phi(t)=\int_G F(g,t)\dd g,
\]
with a single fixed $c_*>0$ and analogous definition for $\mathcal R\psi$. This form is positive semidefinite; we quotient its null space and complete in the induced norm. The map $[\phi]\mapsto\sqrt{c_*}\,\mathcal R\phi$ is isometric. Its test image is exactly $D=C_c^\infty(\Om)$: compactly supported smooth source tests give such functions by integration, and for any $f\in D$ use $F(g,t)=\vartheta(g)f(t)/\sqrt{c_*}$ with $\vartheta\in C_c^\infty(G)$ and $\int_G\vartheta\dd g=1$. The reconstructed sphere function has compact support in $\mathcal M$. In particular the completed positive quotient is $L^2(\Om,\dd^2t)$.

\paragraph{(H3) Cubic convention and square on the common domain.} On a sphere leg take the real generators
\[
 k_b=n_b-(\delta_{bc}-n_bn_c)\partial_c,\qquad j_b=-(n\times\nabla)_b,
\]
with summation over the Cartesian index $c$. For operators on distinct legs define $\mathcal T(X,Y,Z)=\sum_{a,b,c}\epsilon_{abc}X_a^{(1)}Y_b^{(2)}Z_c^{(3)}$, in the leg order $(1,2,3)$ and with $\epsilon_{123}=+1$. Define the source cubic $S_{\rm src}=iD_{\rm src}$ by
\[
 D_{\rm src}=-\tfrac12\big[\mathcal T(B,B,B)+\mathcal T(\bar B,\bar B,\bar B)\big],
 \quad B=k+ij,\quad \bar B=k-ij.
\]
The bar here acts on the generator coefficients, not as an adjoint. Each $k_b,j_b$ is formally skew-symmetric in the sphere norm: the tangential field $\nabla_{S^2}n_b$ has divergence $-2n_b$, while rotation fields have zero divergence. Products on distinct legs commute, so the real cubic $D_{\rm src}=-\mathcal T(k,k,k)+\mathcal T(k,j,j)+\mathcal T(j,k,j)+\mathcal T(j,j,k)$ is formally skew-symmetric and $S_{\rm src}$ is formally symmetric. These differential operators preserve $\Phi_c$.

In the flat gauge the holomorphic generators $B$ are
\[
 ((z^2-1)\partial_z+z,\ -i((z^2+1)\partial_z+z),\ 2z\partial_z+1).
\]
The determinant of their change of basis from $(\partial_z,z\partial_z+1/2,z^2\partial_z+z)$ is $-4i$. In this leg order the holomorphic determinant acting on $Pf(t)$, divided by $P$, has the four coefficients $(p^2,3pp',7p+1,p'/2)$ in descending derivative order. For a direct coefficient computation, start with the vector $(P,0,0,0)$ multiplying $f,f',f'',f'''$. On leg $i$, a generator $v(z_i)\partial_{z_i}+v'(z_i)/2$ maps each component $c_j$ to $(v\partial_{z_i}+v'/2)c_j$ and adds $v(\partial_{z_i}t)c_j$ to the next component. Iterate over the three legs for the six permutations of $v=1,z,z^2$, sum with their signs and divide by $P$. This is the rational chain-rule identity checked in the accompanying archive. The conjugate determinant has basis change $+4i$. Consequently the cubic on the invariant lift is $WS_0f$, with precisely the sign in \eqref{eq:H}.

Pairing an invariant test lift with a compact source test and integrating by parts gives $\mathcal R(S_{\rm src}\phi)=S_0\mathcal R\phi$ in distributions, hence on the smooth test image. In particular null vectors descend to null vectors under $S_{\rm src}$. Since $\Phi_c$ and $D$ are invariant for their respective differential actions, the induced square equals $S_0^2$ on $D$. The extensions in Theorem~\ref{th:main} are taken in the completed quotient Hilbert space, not the original four-leg auxiliary space. The permutations of the four labels fix $t,W$ for the Klein four group and otherwise give the cross-ratio density transformations generated by $R,I$ as in Section~\ref{sec:phase}.

\paragraph{Conditional interpretation.} Thus the abstract theorems apply to the explicitly defined auxiliary rigged quotient. For another realization of a historical zero-label Lorentzian source they apply only if that realization has the same positive Hilbert-space quotient, the above cubic and sign convention, and a common domain containing this $D$ with the stated square action. These are source-admission conditions, not consequences about arbitrary representations. No equivalence of the full source domains, finite-width exterior-label packets or physical volume operators with this model is asserted.

\section{Prior art and limits of the conclusions}
For explicit comparison to \cite{DKKM}, set $E=t\partial_t$, site spin $s=\bar s=1/2$, total spin $h_B=\bar h_B=1/2$, $N=3$, $q_2=-1/2$ and $q_3=i\lambda$. Their holomorphic Baxter differential expression (Eq.~(3.3) in the cited preprint) at these values is
\[
 \mathcal B_q=t^{1/2}E^3t^{1/2}+t^{-1/2}E^3t^{-1/2}-2E^3-\tfrac12 E+iq_3.
\]
Operator composition is read right to left. The identity $t^{1/2}\mathcal B_q t^{1/2}=t(\HH-\lambda)$ follows directly from \eqref{eq:euler}. For the joint problem the gauge $Q=|t|f$ is single-valued and isometric from the flat area norm to $\int|Q|^2\dd^2t/|t|^2$. This is a correspondence of differential solutions and the auxiliary coordinate measures, not a proof of identity of physical spin-chain norms or of the full spin-chain spectrum. In particular the commonly studied gluon site-spin choice is different. The previous monodromy-matching framework must be credited to \cite{DKKM}.

The triangular quasiclassical lattice in \cite[Eq.~(5.13)--(5.17)]{DKM} gives the same leading cube-root spacing $\Gamma(2/3)^3/(2\pi)$ on the real $q_3$ ray and a related modular-three assignment. We do not claim these predictions as original. The results here are precise statements for the resonant differential and graph-domain problem, with a positivity and analytic-product proof rather than an assumed semiclassical matching expansion. The Hermite--Biehler phase principle is classical \cite{dB,MNO}; our candidate contributions concern verifying its model-specific hypotheses and linking it, through the cubic matching identity, to the common graph-domain kernel and rigorous counting estimates.

For comparison with dissipative third-order boundary problems \cite{WAZ,U1,U2}, the unitary interval coordinate $\tau=\int_{-\infty}^x q^{1/3}\dd x$, $u=q^{1/3}y$, maps the real-interval differential expression in \eqref{eq:realode}, divided by $q$, to
\[
 \partial_\tau^3+P_1\partial_\tau+P_1'/2,\qquad P_1=\frac{1-q}{9q^{2/3}},
\]
where the derivative is with respect to $\tau$. It has a singular inverse-square first-derivative coefficient. The homogeneous Frobenius boundary conditions of Theorem~\ref{th:half} set the two left logarithmic coefficients and the right log-square coefficient to zero, giving boundary form $-|b_R|^2$, of rank one on the three remaining complex traces. Thus the strict positive-definite boundary form and the differential expression in \cite[Theorem~2]{WAZ} do not literally cover this realization in that normal form. This is a comparison of stated hypotheses, not an assertion of global non-equivalence or priority. The regular third-order framework of U\u{g}urlu and Baleanu \cite{UB} also treats a more general differential expression with a first-derivative term, formally including the present expression after multiplication by $-i$. Its regular endpoint assumptions do not directly yield the singular Frobenius traces above. Neither a first-derivative term nor a rank-one boundary form alone is claimed to be novel. The relevant singular third-order works \cite{U1,U2} address dissipative boundary conditions/completeness and self-adjoint boundary problems/resolvents, respectively; only their abstracts or previews were available for this comparison. Their theorem-level relation to the present problem requires further full-text comparison, and the general complex Tauberian remainder methodology is established \cite{SA}. The specialized novelty of the present results remains open.

The interval coefficient has an additional classical elliptic description. In terms of $t\in(0,1)$, $\tau=\int_0^t[s(1-s)]^{-2/3}\dd s\in(0,\B)$ and $\partial_\tau=q^{2/3}\partial_t$. Differentiation gives
\[
 (P_1')^2=4P_1^3-\tfrac1{27},\qquad P_1''=6P_1^2,
 \qquad P_1(\tau)\sim\tau^{-2}\quad(\tau\downarrow0).
\]
The real inverse elliptic integral on the decreasing branch from the left pole therefore identifies $P_1(\tau)=\wp(\tau;0,1/27)$, with the same branch continued through its real minimum to the right pole. This is the equianharmonic Weierstrass function (see \cite[\S23.3]{DLMF23}). The differential expression is the formal $g=-1$ specialization of the Halphen family
\[
 \partial_\tau^3-g(g+2)\wp\,\partial_\tau-\tfrac12g(g+2)\wp'.
\]
Indeed the indicial polynomial at a pole is $(\rho-1)(\rho+g)(\rho-g-2)$, which becomes $(\rho-1)^3$ at $g=-1$. The spectral-curve calculation of Mironov and Zuo \cite[\S3]{MZ} assumes natural-number $g$ outside the residue class $2$ modulo $3$, so it does not directly give a theorem for this resonant parameter. We do not assert a new elliptic operator family, nor transfer the commuting-operator conclusions to our boundary problem. At $\lambda=0$ the expression is the symmetric square of $v''+\wp v/4=0$, in the Weierstrass Lam\'e coefficient convention with degree $-1/2$ and zero accessory constant. Varying the Lam\'e accessory constant changes the first-derivative coefficient of the symmetric square; our $\lambda$ instead enters in the zeroth-order term. The interval coordinate is not a global single-valued coordinate on the punctured complex plane.

The general odd-order maximal/minimal-domain framework of Hao, Zhang, Sun and Zettl \cite[Theorems 3.1 and 4.2]{HZSZ} provides a relevant comparison for singular endpoint traces. The homogeneous boundary calculation used above is not a substitute for an identification of traces on a general maximal domain or for a comparison of dissipative realizations in other papers. In particular the strict half-plane conclusion uses the log-free monodromy obstruction in Theorem~\ref{th:half}, not just the rank of the dissipative form. The interval description and this literature comparison do not identify $h$ with a characteristic function in an operator-model theory. A full theorem-level comparison in the resonant Halphen and singular dissipative settings is still required.

\paragraph{Reproducibility and limitations.} The internal evidence archive contains the exact symbolic reductions, directed rational checks of matching zeros and beta integral, the parent reports and replay code. The analysis here does not use those finite certificates as substitutes for proofs. For orientation, $\B\simeq5.29991625085635$ and the leading constant in \eqref{eq:limit} is approximately $0.0617118861177640$. No numerical root list or fitted constant is needed for the theorems. The origin and the first eight positive roots were certified in earlier internal stages; these are reproducibility fixtures rather than additional novelty claims. Independent expert review of the analytic arguments and a complete priority comparison remain outstanding. A separate technical companion, \emph{Real-interval realizations and phase lattices in the resonant Baxter model}, develops the associated interval domains and phase spectra; it is not needed for the proofs in this paper. The reproducibility archive and companion are prepared separately; no repository accession or DOI is asserted here. The physical-model identification remains unproved.

\paragraph{Author disclosures.} This work was primarily AI-generated, including substantial AI assistance in the development of the mathematical arguments, drafting, and finite computational checks. The author has reviewed the work, understands some parts of the proofs, and reasonably believes the results to be correct. The internal analytical reviews and finite checks are not external expert peer review or machine-formal proof verification. The author declares no research funding and no competing interests. Intended public license: \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}